\documentclass{article}
\usepackage{amsmath,amssymb,amsthm,array,longtable,booktabs}
\usepackage[hyphens]{url}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}

\newcommand{\br}[1]{\{#1\}}

\allowdisplaybreaks
\title{A Counterexample to the Plane Jacobian Conjecture Has Degree at Least 220\thanks{This paper is entirely AI-generated, so the exposition may be quite poor. The proofs are due to GPT-6.3 Astra, and the text was written by Claude Opus 5.6. The depositor did not write it, but is sharing it in the hope that the results will be of use to others. Theorems~\ref{total} and~\ref{field} are formalised in Lean \cite{Lean}. The ten results from the literature listed in Section~\ref{inputs} are hypotheses of the Lean theorems.}}
\author{Anonymous}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $f,g\in\mathbb C[x,y]$ have constant nonzero Jacobian determinant and suppose that $\mathbb C[f,g]\neq\mathbb C[x,y]$, so that $(f,g)$ is a counterexample to the plane Jacobian conjecture. We show that $\max(\deg f,\deg g)\geq220$ and that the field extension $\mathbb C(x,y)/\mathbb C(f,g)$ has degree at least $20$. The previous bounds were $126$, due to Nguyen, and $10$, due to Jaswal and Wang. The proof uses the Puiseux expansions at infinity of a general fibre $f=c$. Their branching satisfies strong arithmetic conditions, so that only finitely many branching patterns are possible for a given field degree or a given total degree. The patterns are enumerated, and each of them is excluded. Both theorems are formalised in Lean, with the earlier results that we use as hypotheses.
\end{abstract}

\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
Write $\br{f,g}=f_xg_y-f_yg_x$. The plane Jacobian conjecture, which goes back to Keller \cite{K}, says that if $f,g\in\C[x,y]$ and $\br{f,g}$ is a nonzero constant, then $x$ and $y$ are polynomials in $f$ and $g$. We call a pair with constant nonzero bracket a \emph{Keller pair}, and a Keller pair with $\C[f,g]\neq\C[x,y]$ a \emph{counterexample}. No counterexample is known, and the conjecture is open.

Two numbers measure the size of a hypothetical counterexample. One is its total degree $D=\max(\deg f,\deg g)$. Moh \cite{M} proved that $D>100$. Guccione, Guccione, Horruitiner and Valqui \cite{GGHV} proved that $D\geq125$ unless the two degrees are $72$ and $108$, and Rychlik \cite{R} has recently excluded that pair. Niedbala Giraudin \cite{NG} excluded the degrees $75$ and $125$, and Nguyen \cite{N} gave a different proof that $D>125$. We do not use the results of \cite{N} and \cite{NG}. The other number is the field degree
\[
 d=[\C(x,y):\C(f,g)],
\]
which is the number of preimages of a general point under the map $(f,g)$. Keller showed that $d\neq1$ for a counterexample. The values $2$ to $5$ were excluded by several authors, whose work is described in \cite{J}, and Jaswal \cite{J} excluded $6$, $7$ and $8$. Wang \cite{W} has since excluded $9$, also by building on \cite{J}, and a preprint of Moskowicz \cite{Mos} claims that $d$ is not a prime number. We do not use the last two papers.

We prove the following.

\begin{theorem}\label{total}
If $(f,g)$ is a counterexample, then $\max(\deg f,\deg g)\geq220$.
\end{theorem}

\begin{theorem}\label{field}
If $(f,g)$ is a counterexample, then $[\C(x,y):\C(f,g)]\geq20$.
\end{theorem}

The second theorem is used in the proof of the first. Neither number is a natural barrier. They are the places where we stopped.

\paragraph{The idea of the proof.}
Let $\Gamma$ be the smooth projective model of a general fibre $f=c$. Since $(f,g)$ is unramified, $g$ restricted to $\Gamma$ is a rational function of degree $d$ with no ramification outside the points at infinity. All the information is therefore contained in the Puiseux expansions of the fibre at infinity. Following Jaswal, we arrange these expansions in a tree, whose vertices are the places where a group of expansions that agreed so far first separates. We call such a vertex a split. At each split the leading parts of $f$ and $g$ satisfy a first-order differential equation, and the solvability of this equation in polynomials imposes divisibility conditions on the numbers attached to the split. Some of the paths in the tree end at poles of $g$, and the contributions of these poles add up to $d$.

For fixed $d$ there are only finitely many lists of poles. To make the number of trees finite as well one needs a bound on the size of $f$. This comes from the polynomial part $H$ of a root $f^{1/\alpha}$, where $\alpha/\beta$ is the reduced ratio of the degrees of $f$ and $g$. The poles of $H$ on $\Gamma$ are small, so the discriminant of $H$ over $\C(g)$ has small degree, and this limits the ramification of $g$ on $\Gamma$. On the other hand the ramification is large if the degree of $f$ is large (Lemma~\ref{ram}). For fixed $D$ the number of trees is finite without this step, and here one starts from the top of the tree instead.

In each case a computer enumeration leaves a short list of trees that satisfy all the numerical conditions. The numbers alone do not exclude these, and for each of them one has to look at the polynomials themselves. For $D<220$ and $d\geq20$ there are $57$ such trees, which are given in Table~\ref{rows}.

\paragraph{What is in the paper and what is in the Lean.}
The complete proof is long. The formalisation has about $4800$ files, and many of them treat individual trees. We have not tried to reproduce all of it here. Sections~\ref{tree} to~\ref{root} contain the general tools. Those that are not in \cite{J} are proved here, except that Propositions~\ref{transport} and~\ref{quadratic} come with an outline only. Section~\ref{low} treats the field degrees $9$, $10$ and $11$, and this case shows how the tools work together. Section~\ref{mid} describes what is new at each of the degrees from $12$ to $19$. Section~\ref{deg} explains the enumeration by total degree, gives the full list of surviving trees, and excludes twelve of them by one short argument. For the other $45$ trees, and for the details in Section~\ref{mid}, the proof is in the Lean. There every step is checked, including the enumerations. In some places the Lean argument is organised differently from the description here.

\paragraph{What is not covered.}
The argument does not give a contradiction for all $d$ or for all $D$ at once. The general tools hold in every degree, but the final exclusions were found one tree at a time, and the number of trees grows with the degree.

\section{The results that we use}\label{inputs}
The theorems depend on the following ten statements from the literature. Each is a hypothesis of the Lean theorems, in the form indicated here. Theorem~\ref{field} uses the first nine and Theorem~\ref{total} uses all ten.
\begin{enumerate}
\item Keller \cite{K}: a Keller pair with $d=1$ satisfies $\C[f,g]=\C[x,y]$.
\item \cite[Proposition 1.3]{J}: a counterexample does not have $d\in\{2,3,4,5\}$.
\item \cite[Theorem 1.1]{J}: a Keller pair does not have $d\in\{6,7,8\}$.
\item The normal form of \cite[Sections 2 and 3]{J}, stated in \eqref{normal} below.
\item The local expansion of $g$ in powers of $f$ along the tree, \cite[Lemmas 3.1 and 5.1]{J}.
\item \cite[Lemma 5.3]{J}: if there is only one pole vertex, then $s\geq2$ in the notation of Section~\ref{tree}.
\item The contour estimate \cite[Proposition 6.2]{J} for the polynomial part of a root of $f$.
\item \cite[Lemma 3.1]{J} on the side where $y$ stays bounded, for heights less than $1$.
\item Guccione, Guccione, Horruitiner and Valqui \cite[Theorem 2.1]{GGHV}: a counterexample has $D\geq125$, or its degrees are $72$ and $108$ in some order.
\item Rychlik \cite{R}: there is no Keller pair of degrees $72$ and $108$.
\end{enumerate}

\section{The tree at infinity}\label{tree}
In this section we recall the structure found in \cite[Sections 2--5]{J} and fix the notation.

\subsection*{The normal form}
Let $(f,g)$ be a counterexample. After polynomial automorphisms of the source and of the target, which do not change $d$, there are integers
\begin{equation}\label{normal}
 2\leq\alpha<\beta,\qquad\gcd(\alpha,\beta)=1,\qquad k>l>0,\qquad\alpha\mid\gcd(k,l),
\end{equation}
such that $f$ has degree $k$ in $x$ and $l$ in $y$ and contains the monomial $x^ky^l$, while $g$ has the corresponding degrees $\beta k/\alpha$ and $\beta l/\alpha$ and contains the corresponding monomial. If $(f,g)$ has the least possible $D$ for its orbit under automorphisms, then $D=\beta(k+l)/\alpha$. Put
\[
 A=\alpha+\beta,\qquad w=x+y .
\]
Up to a scalar $f$ is monic in $y$ over $\C[w]$ of degree $k+l$. Let $\Gamma$ be the smooth projective model of a general fibre $f=c$. It is connected, $g$ has degree $d$ on it, and $g$ is unramified at all affine points. The points at infinity lie over $w=\infty$. At $l$ of the $k+l$ Puiseux expansions $y$ is bounded, and these form the \emph{$x$-side}. At the other $k$ the function $x$ is bounded.

\subsection*{Splits}
Consider expansions that share a truncation $\phi$, and write
\[
 y=\phi(w)+\eta w^{-u},\qquad f=w^mP(\eta)+\cdots,
\]
where $\phi$ contains only exponents greater than $-u$. The number $u$ is the \emph{height}, and $m$ is the \emph{growth} of $f$. If $j$ roots of $f=c$ share the truncation and do not separate between two heights, then $m$ decreases with slope $-j$ between them. A \emph{split} is a height at which $P$ has at least two distinct roots. Let $\kappa$ be the common denominator of the exponents up to and including $u$, and let $\kappa/\nu$ be the denominator before $u$. Nonzero roots of $P$ then come in orbits of size $\nu$ under continuation around $w=\infty$.

At a split with $u<1$ that leads to a pole of $g$ we have $P=\mathrm{const}\cdot\chi^i$ with $\deg\chi=a$, where the expansion in input (5) determines $i$, and there is a polynomial $Q$ with
\begin{equation}\label{ode}
 Q'-\frac ba\,\frac{\chi'}{\chi}\,Q=\mathrm{const}\neq0,\qquad \deg Q=b=\frac{ia(1-u)}m\geq2 .
\end{equation}
This is the leading part of the equation $\br{f,g}=\mathrm{const}$. Put $K=\kappa(1-u)$, $\gamma=\kappa m/i$ and $\rho=\gamma/K=a/b$. Then $K$ and $\gamma$ are positive integers and
\begin{equation}\label{arith}
 \gcd(K,\nu)=1,\qquad b\equiv1\bmod\nu .
\end{equation}
A root of $\chi$ of multiplicity $q$ is \emph{descending} if $q>\rho$ and a \emph{side} if $q<\rho$, and equality does not occur. Behind a side there is no pole of $g$, and both $f$ and $g$ have growth $0$ at the height where the growth of $f$ reaches $0$. Behind a descending root there is another split $T$, with
\begin{equation}\label{edge}
 j_T=iq,\qquad i_T\mid i,\qquad q\mid\gcd(a_T,b_T),\qquad \frac{K_T}{\nu_T}\Bigl(1-\frac1{b_T}\Bigr)=\frac{K-\gamma/q}{\epsilon},
\end{equation}
where $\epsilon=\nu$ if the root is zero and $\epsilon=1$ otherwise. We write $z_T$ for the quantity on either side of the last equation.

The paths end at \emph{pole vertices}. A pole vertex has data $(t,s,\nu)$ with
\begin{equation}\label{pole}
 (i,a,b,K)=(1,s\alpha,sA,tA),\qquad\nu\mid\alpha\ \text{or}\ \nu\mid\beta,\qquad\nu\mid sA-1,\qquad\gcd(t,\nu)=1 .
\end{equation}
Here $P$ has simple roots. Each of the poles of $g$ at this vertex has order $t\beta$, except that a root at zero gives a pole of order $t\beta/\nu$. Counting orders, one finds that the vertex contributes $st\alpha\beta/\nu$ to $d$, and therefore
\begin{equation}\label{sum}
 d=\sum\frac{st\alpha\beta}\nu ,
\end{equation}
where the sum is over the pole vertices, one from each class of conjugate ones.

\begin{lemma}\label{integral}
At a split, $bq/a$ is not an integer for every root multiplicity $q$ of $\chi$. In particular $a\nmid b$ and $ia/\gcd(a,b)\geq2i$.
\end{lemma}
\begin{proof}
Suppose that $bq/a$ is an integer for every $q$. Then there is a polynomial $U$ of degree $b$ with $U^a=\chi^b$ up to a scalar, and $U'=(b/a)(\chi'/\chi)U$. Subtract a multiple of $U$ from $Q$ to cancel the term of degree $b$. The remainder $Q_1$ satisfies \eqref{ode} with the same constant, so it is not zero. It has degree $r<b$, and it vanishes at each root of $\chi$, since otherwise the left side of \eqref{ode} would have a pole there. The left side grows like a nonzero multiple of $(r-b)\eta^{r-1}$, and so $r=1$. But $\chi$ has two distinct roots, which is a contradiction.
\end{proof}

\section{Ramification on the $x$-side}
Let $R_x$ be the sum of $e-1$ over the points of $\Gamma$ on the $x$-side, where $e$ is the ramification index of $g$. Jaswal \cite[Lemma 5.16]{J} shows that $R_x\geq(k-l)/2$. We need a second bound, which is usually stronger.

\begin{lemma}\label{ram}
$R_x\geq k-l-\gcd(k,l)$.
\end{lemma}
\begin{proof}
Consider a group of $j$ expansions on the $x$-side before its next split. Let $p$ be the denominator of its common truncation, which is also the number of its conjugates, and write the growth of $f$ at height $v$ as $C-jv$. The number $pC$ is an integer. We claim that the points in the group and its conjugates contribute at least
\begin{equation}\label{contact}
 p(C-j)-\gcd(j,pC)
\end{equation}
to $R_x$. On the whole $x$-side $j=l$, $p=1$ and $C=k$, so the claim proves the lemma.

Suppose first that there is no further split before the growth reaches $0$, at height $u=C/j$. The denominator is then $N=pj/\gcd(j,pC)$. For general $c$ the $j$ roots have distinct nonzero coefficients at this height, and the $pj$ expansions in question form $\gcd(j,pC)$ points. At each of them $g$ has ramification index $N(u-1)$, by the Jacobian equation. The sum of $N(u-1)-1$ over these points is exactly \eqref{contact}.

Suppose now that there is a split at height $u$ with positive growth $m$. Let $P=p\nu$ be the new denominator and put $D_0=Pm$ and $U=Pu$, which are integers. Let $j_0\geq0$ be the multiplicity of zero as a coefficient, and let $j_1,j_2,\dots$ be the multiplicities for the orbits of nonzero coefficients, so that $j=j_0+\nu\sum_{r\geq1}j_r$. The group for $j_r$ has $C_r=m+j_ru$. Its denominator is $P$ if $r\geq1$ and $p$ if $r=0$. Put $h=\gcd(j,pC)$ and $h_r=\gcd(j_r,D_0)$ for $r\geq1$, and if $j_0>0$ put $h_0=\gcd\bigl(j_0,(D_0+j_0U)/\nu\bigr)$. By induction \eqref{contact} holds for the groups after the split. Since $pC=(D_0+jU)/\nu$, the sum of these bounds minus \eqref{contact} equals
\[
 \sum_{r\geq1}(D_0-h_r)+h-h_0\quad\text{if }j_0>0,\qquad
 \sum_{r\geq1}(D_0-h_r)+h-\frac{D_0}\nu\quad\text{if }j_0=0 .
\]
In the second case $D_0/\nu=pC-jU/\nu$ is an integer. Write $h_0$ for it in that case. In both cases $h_0$ divides $D_0$, and $h$ is a multiple of $\gcd(h_0,h_1,h_2,\dots)$ by the formulas for $j$ and $pC$. If $e$ and $h'$ divide $D_0$, then
\[
 e-\gcd(e,h')\leq D_0-h' .
\]
This is clear if $e$ or $h'$ equals $D_0$, and otherwise both are at most $D_0/2$. Starting from $e=h_0$ and applying the inequality for $h'=h_1,h_2,\dots$ in turn, we obtain $h_0-\gcd(h_0,h_1,\dots)\leq\sum(D_0-h_r)$. Hence the differences above are not negative.
\end{proof}

The next fact is used to stop sides from splitting further. For a split $V$ with data as in Section~\ref{tree} the expansion of $g$ in powers of $f$ contains certain fractional powers, and $i_V$ is the least common multiple of their denominators.

\begin{proposition}\label{transport}
Let $V$ be a split leading to poles. Behind a side of $V$ the number of roots in every group, up to and including the height where the growth of $f$ is $0$, is divisible by $i_V$. Every such number on the $x$-side is divisible by the least common multiple of the numbers $j_V/\gcd(j_V,b_V)$ over all splits $V$ leading to poles.
\end{proposition}
\begin{proof}[Idea of the proof]
Along a path through a side the ratio $(1-v)/m(v)$ decreases with the height $v$, because its derivative has the sign of $j(1-v)-m(v)$, which is negative and stays negative. One expands all the fractional powers of $f$ that occur at $V$ around the single monomial that dominates $f$ between two splits. Comparing weights shows that the remainder, which is small at $V$, stays small along the path. The same fractional powers of $f$ are therefore visible at each later split. Each of them has to be rational there, and so its denominator divides every root multiplicity.
\end{proof}

\section{The approximate root}\label{root}
Let $H$ be the polynomial part in $y$, over $\C[w]$, of $f^{1/\alpha}$. It has degree $(k+l)/\alpha$. For a pole vertex $V$ let $F$ be the split before it. We say that $V$ is \emph{separated} if
\begin{equation}\label{sep}
 \kappa_V(u_V-u_F)\geq t_V .
\end{equation}
In terms of the data at $F$ the left side is $\nu_VK_F/\epsilon-At_V$. If all pole vertices are separated, then \cite[Proposition 6.2]{J} gives the inequality of divisors on $\Gamma$
\begin{equation}\label{H}
 (H)_\infty\leq\frac1\beta(g)_\infty .
\end{equation}
Separation is not automatic, and in each degree it has to be checked from the list of poles.

\subsection*{The discriminant}
Let $n$ be the degree of $H$ over $\C(f,g)$, so that $n\mid d$.

\begin{lemma}\label{disc}
Assume \eqref{H} and $n=d$. Then $R_x\leq d(d-1)/\beta$.
\end{lemma}
\begin{proof}
Consider the $d$ conjugates of $H$ over the function field of the $g$-line. By \eqref{H} they have no poles over finite values of $g$, and the product of their squared differences is a nonzero polynomial in $g$ of degree at most $d(d-1)/\beta$. At a point of ramification index $e$ over a finite value of $g$ the corresponding $e$ conjugates of $H$ differ by functions of valuation at least $1/e$. They contribute at least $2\binom e2\frac1e=e-1$ to the order of vanishing. The points of the $x$-side lie over finite values of $g$.
\end{proof}

Together with Lemma~\ref{ram} this bounds $k-l$, and so does the inequality $R_x\geq(k-l)/2$. At each split put $\Delta=i\gamma(b-1)/\nu$. At the first split $\Delta=k-l$, and along a descending edge $\Delta$ strictly decreases. In fact the value at a split exceeds the sum of the values at its descending children. Only finitely many trees are therefore possible for given $d$.

\subsection*{The case where $g$ is rational in $H$}
It remains to show that $n=d$. The next two propositions say that $n$ is not too small.

\begin{proposition}\label{rational}
If all pole vertices are separated, then $g\notin\C(f,H)$.
\end{proposition}
\begin{proof}
At a pole vertex $V$ put $\omega=w^{-1/\kappa_V}$. By separation and the contour integral for $H$ we have in the chart at $V$
\[
 f=\omega^{-\alpha t}(P(\eta)+\cdots),\qquad g=\omega^{-\beta t}(R(\eta)+\cdots),\qquad H=\omega^{-t}(h(\eta)+\cdots),
\]
where $P$ has $\alpha s$ simple roots and no root in common with $R$, and $\deg h=s$. We use three facts.

(a) For each $c\in\C$ every component of the curve $f=c$ has a branch at infinity on which $g$ has a pole, because $dg\neq0$ along the curve. This branch passes through a root of $P$ in the chart of some pole vertex. Hence a nonconstant polynomial, all of whose irreducible factors divide polynomials of the form $f-c$, has a leading polynomial with a root in the chart of some pole vertex.

(b) Conversely, by the implicit function theorem a branch of $f=c$ passes through each root $\eta_0$ of $P$, for every $c$. The constant $c$ enters its expansion only at relative order $\omega^{\alpha t}$, and $\alpha t>t$. So the value of $H$ at such a point, if it is finite, does not depend on $c$. Since $s<\alpha s$ we have $h(\eta_0)\neq0$ for some $\eta_0$, and $H$ is unbounded on every curve $f=c$.

(c) The leading polynomial of $\br{f,H}$ is a multiple of $W=\alpha Ph'-P'h$, with growth $\omega^{t(\beta-1)}$. It is not zero, as $P$ is not a power. At a root of $P$ it vanishes to the same order as $h$.

Suppose that $g=A_1(f,H)/A_0(f,H)$ in lowest terms. By (b) no factor $X-c$ divides $A_0(X,Y)$. Applying $\br{f,\cdot}$ gives
\[
 \br{f,H}\bigl(A_{1,Y}(f,H)-gA_{0,Y}(f,H)\bigr)=\br{f,g}A_0(f,H),
\]
so every irreducible factor of $\br{f,H}$ divides $A_0(f,H)$. Along such a factor both $A_0(f,H)$ and $A_1(f,H)$ vanish, hence $f$ and $H$ are constant, and the factor divides some $f-c$. If $A_0$ were constant, $\br{f,H}$ would be a nonzero constant, which contradicts the decay in (c). So $A_0(f,Y)$ has a root in an algebraic closure of $\C(f)$. The function $H$ takes this value on the generic fibre, and it does so at a pole of $g$. By (b) the root is a complex number $c_0$. It follows that all irreducible factors of $H-c_0$ divide polynomials $f-c$. Since $f-c$ is square-free, each such factor $V_0$ divides $\br{f,V_0}$, and therefore $H-c_0$ divides $\br{f,H}$.

Put $L=\br{f,H}/(H-c_0)$. All irreducible factors of $L$ divide polynomials $f-c$, so the roots of its leading polynomial in the chart at $V$ are roots of $P$. But this leading polynomial is a multiple of $W/h$, which has no zero at a root of $P$ by (c). By (a) $L$ is constant. On the other hand $L$ has order $t\beta>0$ in $\omega$, which is a contradiction.
\end{proof}

\begin{proposition}\label{quadratic}
If all pole vertices are separated, then $n>2\beta$.
\end{proposition}
\begin{proof}[Outline of the proof]
Let $r=[\C(f,g,H):\C(f,H)]$. By \eqref{H} we have $r\leq n/\beta$, and $r\neq1$ by Proposition~\ref{rational}. So if $n\leq2\beta$, then $n=2\beta$ and $r=2$. In this case equality holds in \eqref{H}, and one finds that $g$ is integral over $\C[f,H]$. Write $g=U(f,H)+V(f,H)T$ with $T^2=B(f,H)$ and $B$ square-free. Comparing the zeros of $\br{f,H}$ with those of $T$ shows that $\br{f,H}$ is a constant multiple of $T$. At a pole of $g$ on the generic fibre $H$ has a pole of smaller order than $g$, so $dH/dg=\br{f,H}/\br{f,g}$ vanishes there. But $T^2=B(f,H)$ is a nonzero polynomial in $H$ over the constants of the fibre, and it does not vanish at a pole of $H$.
\end{proof}

\section{Field degrees 9, 10 and 11}\label{low}
For given $d$, the conditions \eqref{pole} and \eqref{sum} leave finitely many lists of pole vertices, because each vertex contributes at least $\beta$. For $d\leq11$ they are as follows, with entries $(t,s,\nu)$.
\begin{center}
\begin{tabular}{rcl}
\toprule
$d$&$(\alpha,\beta)$&Lists of pole vertices\\\midrule
$9$&$(2,3)$&$(1,3,2)$;\quad$(1,1,1),(1,1,2)$;\quad$3(1,1,2)$\\
&$(3,4)$, $(3,8)$&$(1,3,4)$;\quad$(1,3,8)$\\
$10$&$(2,3)$&$(1,5,3)$;\quad$(1,1,1),(1,2,3)$;\quad$2(1,1,2),(1,2,3)$\\
&$(3,4)$, $(2,5)$&$(1,1,2),(1,1,3)$;\quad$2(1,1,2)$\\
&$(3,5)$, $(4,5)$&$(1,2,3)$;\quad$2(1,1,4)$\\
&$(2,9)$, $(5,9)$&$(1,5,9)$;\quad$(1,2,9)$\\
$11$&$(2,3)$&$(1,1,2),(2,2,3)$;\quad$(1,1,2),2(1,2,3)$\\
&$(2,5)$&$(1,1,2),(1,3,5)$\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Separation.}
We have to check \eqref{sep}. At a vertex $V$ where it fails,
\begin{equation}\label{fail}
 \frac{At}{\nu_V}<\frac K\epsilon<\frac{(A+1)t}{\nu_V},\qquad K-\frac\gamma q=\epsilon z_V,\qquad z_V=\frac t{\nu_V}\Bigl(A-\frac1s\Bigr),
\end{equation}
where $K$, $\gamma$, $\epsilon$ belong to the split $F$ before $V$. No integer satisfies these inequalities with $\epsilon=1$ for the lists above, so the edge to $V$ goes through a root at zero and $\nu_F>1$. One computes from \eqref{fail} that
\[
 \rho<\frac{q(1+1/s)}{A+1}\leq1 .
\]
Hence there are no sides at $F$, and another descending root must exist. This already excludes the lists with one vertex. In the other lists some split or pole vertex $T$ lies behind a nonzero root of $\chi$ and has $z_T\geq K-\gamma$. One checks with \eqref{edge} and Lemma~\ref{integral} that this is too large for the poles that are left in the list.

\paragraph{The enumeration.}
Since $n$ divides $d$ and $n>2\beta\geq6$ by Proposition~\ref{quadratic}, we have $n=d$. So Lemma~\ref{disc} applies, and with $C=\lfloor d(d-1)/\beta\rfloor$ we have $k-l\leq2C$. Starting from each list of poles one now builds all trees upwards, using \eqref{arith}, \eqref{edge}, Lemma~\ref{integral}, the strict decrease of $\Delta$, and the fact that $\chi$ has at most $b$ distinct roots. At the top one imposes Lemmas~\ref{ram} and~\ref{disc}. Only six cases remain.
\begin{center}
\begin{tabular}{rccccc}
\toprule
$d$&$(\alpha,\beta)$&pole&$k,l$&bound of Lemma~\ref{ram}&$C$\\\midrule
$9$&$(2,3)$&$(1,3,2)$&$40,10$&$20$&$24$\\
$9$&$(3,4)$&$(1,3,4)$&$36,12$&$12$&$18$\\
$10$&$(2,3)$&$(1,5,3)$&$42,14$&$14$&$30$\\
$10$&$(2,3)$&$(1,5,3)$&$70,42$&$14$&$30$\\
$10$&$(2,3)$&$(1,5,3)$&$84,42$&$21$&$30$\\
$10$&$(2,3)$&$(1,5,3)$&$112,56$&$28$&$30$\\\bottomrule
\end{tabular}
\end{center}
In the first three cases the degree $\beta(k+l)/\alpha$ is $75$, $64$ and $84$, which is impossible by \cite[Theorem 2.1]{GGHV}. In the last three $1<k/l\leq2$, and these are excluded by the following lemma.

\begin{lemma}\label{line}
Let a group of roots of $f=c$ on which $y$ (or $x$) stays bounded reach growth $0$ at a height $u\leq2$, with no fractional exponent in its common truncation. Then $(f,g)$ is not a Keller pair.
\end{lemma}
\begin{proof}
We take $y$ bounded and use $x$ as the large variable. The form $f\,dg-\br{f,g}\,x\,dy$ is closed with polynomial coefficients, hence exact, and $f\,dg=c\,dg$ on the fibre. So $x\,dy$ has residue zero at each point of $\Gamma$ in the group. In a local parameter with $x=\tau^{-N}$ this residue is, up to sign, $N$ times the coefficient of $x^{-1}$ in $y$. This coefficient is therefore zero. The truncation contains only integral exponents greater than $-2$, and so it is a constant $y_0$. At height $u$ both $f$ and $g$ have growth $0$. In particular they are bounded on the line $y=y_0$ as $x\to\infty$. A bounded polynomial in $x$ is constant, so $f_x=g_x=0$ on this line, and the bracket vanishes there.
\end{proof}

In the last three cases the $x$-side does not split before height $1$ by \cite[Lemma 4.2]{J}, and it cannot split at height $1$ because the coefficient of $x^{-1}$ is zero. If it does not split at all, it reaches growth $0$ at height $k/l\leq2$, which is impossible by Lemma~\ref{line}. If it splits between heights $1$ and $k/l$, we apply \eqref{contact} to the groups after the split. All multiplicities are even, because $\alpha=2$. The sum of the bounds exceeds $30$, except for $(k,l)=(70,42)$ with a first split at height $3/2$ into two conjugate groups of $14$ roots and a remaining group of $14$ roots at zero. By the same count this last group does not split again. It then has an integral truncation and reaches growth $0$ at height $2$, which contradicts Lemma~\ref{line}. Hence $d\geq12$.

\section{Field degrees 12 to 19}\label{mid}
The plan is the same for the remaining degrees. One lists the possible poles, proves \eqref{H}, shows that $n=d$ or treats the smaller values of $n$, and enumerates the trees. The numbers of pole lists are
\begin{center}
\begin{tabular}{c|cccccccc}
$d$&$12$&$13$&$14$&$15$&$16$&$17$&$18$&$19$\\\hline
lists&$22$&$6$&$12$&$23$&$35$&$13$&$49$&$22$
\end{tabular}
\end{center}
We describe what is new in each degree.

\paragraph{Degree 12.}
Propositions~\ref{rational} and~\ref{quadratic} give $n=12$. One tree remains, with $(\alpha,\beta)=(2,5)$, $(k,l)=(42,14)$ and one pole vertex $(2,3,5)$. The $x$-side has $14$ points of index $2$, so $\Gamma$ has genus one and $H$ has degree $2$ on it. In suitable coordinates $U$ and $v$ on the plane one can write
\[
 f=U^2+(v^2+Bv+A_0)U+\lambda v
\]
with constants $A_0$, $B$, $\lambda$, where $c$ below denotes the general value of $f$. On the curve $f=c$, which is a double cover of the $v$-line branched over the zeros of the quartic $(v^2+Bv+A_0)^2+4(c-\lambda v)$, the differential $dg$ has an explicit form. That it is exact forces first $A_0=B=\lambda=0$ and then a contradiction.

\paragraph{Degrees 13, 14 and 15.}
At degree $13$ one list allows a failure of \eqref{sep}, but \eqref{H} still follows from the contour integral. A single tree remains. It has $(k,l)=(200,100)$, and it is excluded by Lemmas~\ref{ram} and~\ref{line}. At degree $14$ the value $n=7$ has to be excluded separately, by a calculation of the same kind as in Proposition~\ref{quadratic}. No tree remains for $n=14$. At degree $15$ most of the remaining trees are excluded by Proposition~\ref{transport} together with Lemma~\ref{line}. A side with simple roots cannot split again, and so it reaches growth $0$ at height $2$.

\paragraph{Degree 16.}
Here \eqref{sep} can fail for the list with the single pole $(1,8,5)$, where \eqref{H} still holds, and smaller values of $n$ have to be treated. The new tool is a formula that expresses $d$ as a sum of local intersection numbers over the groups that reach growth $0$. It bounds the number of such groups and their ramification, and it replaces the discriminant where Lemma~\ref{disc} is too weak.

\paragraph{Degrees 17, 18 and 19.}
At these degrees the numerical conditions leave larger families of trees, and they are excluded by an estimate for $T=f-H^2$ when $\alpha=2$. Cut out from a general fibre suitable discs around the poles of $g$. Outside these discs $T$ is regular, and on their boundaries a contour integral bounds it by a power of $f$. By the maximum principle
\[
 |T|\leq C_0|f|^{\theta}
\]
on the whole complement, with an explicit $\theta<1/2$. On the other hand, the leading coefficient of $T$ at the last split before a pole can be computed from the pole. In most of the trees its degree is too large for this bound. In the others it attains the bound, and the leading term can then be followed to the first split and down to a second branch of the tree, where it contradicts the corresponding calculation. At degree $18$ the values $n=9$ and $n=18$ are both possible, and several trees with $(\alpha,\beta)=(3,4)$, $(2,5)$ and $(3,8)$ need separate polynomial calculations.

\section{The total degree}\label{deg}
Suppose now that $D<220$ for some counterexample. Choose one with the least $D$. In the normal form \eqref{normal} write
\[
 k=\alpha aC,\qquad l=\alpha bC,\qquad \gcd(a,b)=1,\qquad D=\beta C(a+b).
\]
In this section $a$ and $b$ have this meaning. By Theorem~\ref{field} we have $d\geq20$, and $D\geq125$ by \cite{GGHV} and \cite{R}.

\subsection*{The enumeration}
The tree is now built from the top. Consider a split $F$ on a path to a pole. Let $i'$ be the number $i$ of the split before it, or $\alpha C$ if $F$ is the first one. Let $q$ be the number of roots in the group at $F$ divided by $i'$. By Proposition~\ref{transport} and \eqref{edge} there are positive integers $m$, $p$ and $h$ such that
\begin{equation}\label{forward}
 i=\frac{i'}m,\quad m\geq2,\quad m\nmid p,\quad K=hp,\quad\gamma=hm,\quad \Delta=\frac{i'h(qp-1)}\nu .
\end{equation}
At the first split $q=a$ and $\Delta=i'(a-b)$. Since $\gcd(K,\nu)=1$, the numbers $h$ and $\nu$ are determined by $q$, $\Delta$, $p$ and $i'$, and so the split is given by the triple $(m,p,\nu)$ and the multiplicities of the roots of its polynomial $\chi$, which has degree $mq$. A root of multiplicity $q'$ is descending if $pq'>m$ and a side if $pq'<m$. For a descending root the next split has $q'$ in place of $q$, and $\Delta$ changes by \eqref{edge}. Since $\alpha\mid i$ and $i$ decreases at every step, the recursion ends after finitely many steps.

Table~\ref{rows} contains all trees with $125\leq D<220$ and $d\geq20$ that satisfy these conditions and those of Section~\ref{tree}. The notation is as follows. The pair in the first column consists of the degrees of $f$ and $g$. Each split is written as $(m,p,\nu)[\dots]$, where the brackets contain the multiplicities of the roots of $\chi$, once for each orbit. An exponent counts repeated multiplicities, the subscript $0$ marks a root at zero, and the descending roots are underlined. The splits are listed from the top, and the last column but one lists the pole vertices $(t,s,\nu)$.

\begin{small}
\begin{longtable}{@{}rrr>{\raggedright}p{4.9cm}>{\raggedright}p{2.5cm}l@{}}
\caption{The trees with $125\leq D<220$ and $d\geq20$}\label{rows}\\
\toprule
degrees&$d$&$k,l$&splits&poles&\\\midrule
\endfirsthead
\toprule
degrees&$d$&$k,l$&splits&poles&\\\midrule
\endhead
\bottomrule
\endfoot
$84,126$&$20$&$70,14$&$(7,3,7)[\underline{5}]$&$(2,5,3)$&\\
$90,135$&$24$&$72,18$&$(9,7,9)[\underline{4}]$&$(1,4,1)$&\\
$96,144$&$21$&$80,16$&$(2,1,1)[1^{3},\underline{7}]$, $(4,3,4)[\underline{7}]$&$(1,7,2)$&$\ast$\\
$98,147$&$36$&$84,14$&$(7,6,7)[\underline{6}]$&$(1,6,1)$&\\
$112,160$&$21$&$84,28$&$(4,3,4)[\underline{3}]$&$(1,3,10)$&\\
$99,165$&$21$&$72,27$&$(3,2,3)[1,\underline{7}]$&$(1,7,5)$&\\
$110,165$&$21$&$90,20$&$(5,4,5)[\underline{2}^{3},\underline{3}]$&$3(1,2,3)$, $(1,3,2)$&\\
$110,165$&$22$&$90,20$&$(5,4,5)[1,\underline{2},\underline{3}^{2}]$&$(1,2,3)$, $2(1,3,2)$&\\
$110,165$&$27$&$90,20$&$(5,4,5)[\underline{3}^{3}]$&$3(1,3,2)$&\\
$112,168$&$21$&$88,24$&$(4,3,4)[1^{4},\underline{7}]$&$(1,7,2)$&\\
$112,168$&$21$&$96,16$&$(2,1,1)[1^{5},\underline{7}]$, $(4,3,4)[\underline{7}]$&$(1,7,2)$&$\ast$\\
$125,175$&$21$&$100,25$&$(5,4,5)[1,\underline{3}]$&$(1,3,5)$&\\
$108,180$&$21$&$81,27$&$(3,1,1)[1,\underline{8}]$, $(3,2,3)[1,\underline{7}]$&$(1,7,5)$&\\
$120,180$&$22$&$90,30$&$(15,3,4)[1_0,\underline{11}]$&$(1,11,3)$&\\
$120,180$&$21$&$96,24$&$(3,1,1)[1,\underline{11}]$, $(4,3,4)[1^{4},\underline{7}]$&$(1,7,2)$&\\
$120,180$&$21$&$100,20$&$(2,1,1)[1,\underline{9}]$, $(5,4,5)[\underline{2}^{3},\underline{3}]$&$3(1,2,3)$, $(1,3,2)$&$\ast$\\
$120,180$&$21$&$100,20$&$(2,5,6)[\underline{4}_0,\underline{1}]$, $(5,4,5)[\underline{2}^{2}]$, $(5,4,1)[\underline{2},\underline{3}]$&$3(1,2,3)$, $(1,3,2)$&\\
$120,180$&$22$&$100,20$&$(2,1,1)[1,\underline{9}]$, $(5,4,5)[1,\underline{2},\underline{3}^{2}]$&$(1,2,3)$, $2(1,3,2)$&$\ast$\\
$120,180$&$22$&$100,20$&$(2,5,6)[\underline{4}_0,\underline{1}]$, $(5,4,5)[1,\underline{3}]$, $(5,4,1)[\underline{2},\underline{3}]$&$(1,2,3)$, $2(1,3,2)$&\\
$120,180$&$23$&$100,20$&$(2,5,6)[\underline{4}_0,\underline{1}]$, $(5,4,5)[\underline{2}^{2}]$, $(5,13,4)[\underline{1}_0,\underline{1}]$&$(1,1,2)$, $2(1,2,3)$, $(2,1,1)$&\\
$120,180$&$24$&$100,20$&$(2,5,6)[\underline{4}_0,\underline{1}]$, $(5,4,5)[1,\underline{3}]$, $(5,13,4)[\underline{1}_0,\underline{1}]$&$(1,1,2)$, $(1,3,2)$, $(2,1,1)$&\\
$120,180$&$27$&$100,20$&$(2,1,1)[1,\underline{9}]$, $(5,4,5)[\underline{3}^{3}]$&$3(1,3,2)$&$\ast$\\
$135,180$&$33$&$99,36$&$(3,2,3)[\underline{11}]$&$(1,11,4)$&\\
$144,180$&$25$&$112,32$&$(4,3,4)[1^{2},\underline{5}]$&$(1,5,4)$&\\
$144,180$&$32$&$120,24$&$(6,5,6)[1,\underline{4}]$&$(2,4,5)$&\\
$126,189$&$20$&$98,28$&$(7,3,4)[1_0,1^{2},\underline{5}^{2}]$&$2(1,5,3)$&\\
$126,189$&$20$&$98,28$&$(7,3,4)[1_0,2,\underline{5}^{2}]$&$2(1,5,3)$&\\
$126,189$&$32$&$108,18$&$(3,1,1)[1^{2},\underline{8}^{2}]$, $2(3,2,3)[\underline{8}]$&$2(1,8,3)$&\\
$126,189$&$32$&$108,18$&$(3,1,1)[2,\underline{8}^{2}]$, $2(3,2,3)[\underline{8}]$&$2(1,8,3)$&\\
$128,192$&$22$&$96,32$&$(4,3,4)[\underline{3}]$, $(4,2,1)[1,\underline{11}]$&$(1,11,3)$&\\
$128,192$&$22$&$96,32$&$(8,3,4)[\underline{6}]$, $(2,1,1)[1,\underline{11}]$&$(1,11,3)$&\\
$128,192$&$24$&$112,16$&$(8,7,8)[1,\underline{2}^{3}]$&$3(2,2,3)$&\\
$128,192$&$42$&$112,16$&$(2,1,1)[\underline{7}^{2}]$, $2(4,3,4)[\underline{7}]$&$2(1,7,2)$&\\
$144,192$&$33$&$108,36$&$(4,1,1)[1,\underline{11}]$, $(3,2,3)[\underline{11}]$&$(1,11,4)$&\\
$112,196$&$21$&$84,28$&$(7,5,7)[\underline{3}]$&$(1,3,4)$&\\
$120,200$&$21$&$90,30$&$(10,3,4)[2_0,\underline{7}]$&$(1,7,5)$&\\
$150,200$&$28$&$105,45$&$(5,3,5)[\underline{7}]$&$(1,7,3)$&\\
$150,200$&$22$&$120,30$&$(5,4,5)[1,\underline{3}]$, $(2,5,2)[\underline{4}_0,\underline{1}]$&$(1,1,2)$, $(1,4,3)$&\\
$160,200$&$25$&$128,32$&$(2,1,1)[1,\underline{7}]$, $(4,3,4)[1^{2},\underline{5}]$&$(1,5,4)$&$\ast$\\
$138,207$&$32$&$102,36$&$(3,2,3)[1,\underline{8}^{2}]$&$2(1,8,3)$&\\
$144,208$&$27$&$108,36$&$(4,3,4)[\underline{3}]$&$(1,3,13)$&\\
$126,210$&$25$&$90,36$&$(3,2,3)[\underline{5}]$, $(2,3,2)[\underline{5}]$&$(1,5,3)$&\\
$140,210$&$20$&$112,28$&$(2,1,1)[1,\underline{7}]$, $(7,3,4)[1_0,1^{2},\underline{5}^{2}]$&$2(1,5,3)$&$\ast$\\
$140,210$&$20$&$112,28$&$(2,1,1)[1,\underline{7}]$, $(7,3,4)[1_0,2,\underline{5}^{2}]$&$2(1,5,3)$&$\ast$\\
$140,210$&$27$&$112,28$&$(14,4,5)[1_0,1^{2},\underline{9}]$&$(1,9,2)$&\\
$140,210$&$27$&$112,28$&$(14,4,5)[1_0,2,\underline{9}]$&$(1,9,2)$&\\
$140,210$&$21$&$120,20$&$(2,1,1)[1^{3},\underline{9}]$, $(5,4,5)[\underline{2}^{3},\underline{3}]$&$3(1,2,3)$, $(1,3,2)$&$\ast$\\
$140,210$&$22$&$120,20$&$(2,1,1)[1^{3},\underline{9}]$, $(5,4,5)[1,\underline{2},\underline{3}^{2}]$&$(1,2,3)$, $2(1,3,2)$&$\ast$\\
$140,210$&$27$&$120,20$&$(2,1,1)[1^{3},\underline{9}]$, $(5,4,5)[\underline{3}^{3}]$&$3(1,3,2)$&$\ast$\\
$144,216$&$32$&$108,36$&$(6,1,1)[1,\underline{17}]$, $(3,2,3)[1,\underline{8}^{2}]$&$2(1,8,3)$&\\
$144,216$&$21$&$120,24$&$(3,1,1)[1^{4},\underline{11}]$, $(4,3,4)[1^{4},\underline{7}]$&$(1,7,2)$&\\
$144,216$&$21$&$120,24$&$(3,1,1)[1^{2},2,\underline{11}]$, $(4,3,4)[1^{4},\underline{7}]$&$(1,7,2)$&\\
$144,216$&$21$&$120,24$&$(3,1,1)[2^{2},\underline{11}]$, $(4,3,4)[1^{4},\underline{7}]$&$(1,7,2)$&\\
$144,216$&$32$&$126,18$&$(3,1,1)[1^{5},\underline{8}^{2}]$, $2(3,2,3)[\underline{8}]$&$2(1,8,3)$&\\
$144,216$&$32$&$126,18$&$(3,1,1)[1^{3},2,\underline{8}^{2}]$, $2(3,2,3)[\underline{8}]$&$2(1,8,3)$&\\
$144,216$&$32$&$126,18$&$(3,1,1)[1,2^{2},\underline{8}^{2}]$, $2(3,2,3)[\underline{8}]$&$2(1,8,3)$&\\
$144,216$&$42$&$128,16$&$(2,1,1)[1^{2},\underline{7}^{2}]$, $2(4,3,4)[\underline{7}]$&$2(1,7,2)$&$\ast$\\
\end{longtable}
\end{small}

\subsection*{Twelve trees}
The trees marked with an asterisk are excluded together.

\begin{proposition}\label{bank}
There is no counterexample whose first split has $(m,p,\nu)=(2,1,1)$ and a simple root of $\chi$.
\end{proposition}
\begin{proof}
At the first split $\kappa=\nu=1$, and \eqref{forward} gives $K=h$ and $\gamma=2h$. Since $K\leq\kappa$, we have $h=1$, and therefore $u=1-K/\kappa=0$. The growth of $f$ at this split is $m_F=i\gamma/\kappa=2i$. A simple root of $\chi$ has multiplicity less than $\rho=2$, so it is a side. The corresponding group has $i$ roots. By Proposition~\ref{transport} the number of roots in every later group behind it is divisible by $i$, so this group never splits. Its growth decreases from $2i$ with slope $-i$ and reaches $0$ at height $2$. A fractional exponent in the truncation would give several conjugate expansions in the group and hence a split. So the truncation is integral, and Lemma~\ref{line}, applied with $x$ bounded, gives a contradiction.
\end{proof}

\subsection*{The other trees}
The remaining $45$ trees are excluded one by one, or a few at a time, in the Lean. The calculations are of the following kinds.

In many trees the $x$-side does not split, by Proposition~\ref{transport}. One can then choose coordinates such as
\[
 s=\frac1x,\qquad z=x^3y-\rho_0x
\]
in which $f$ and $g$ are still polynomials, with an explicit nonconstant bracket, and in which the first split and the poles give bounds for the degrees with two different weights. Few monomials satisfy both bounds. The pair $(f,g)$ then depends on finitely many parameters, and the bracket equation becomes a system of polynomial equations for them, which has no solution. An example is the tree of degrees $135$ and $180$ with $d=33$, which was the last one to be excluded. There the first coefficients of a root of $f$ are compared at the two ends of the tree. This gives polynomial equations for a few of these coefficients, and they have no common solution.

In other trees one counts ramification over finite values of $g$ on the $x$-side and behind the sides, as in Lemma~\ref{ram}, and compares the result with the number of sheets that are left. This excludes for example the two trees of degrees $128$ and $192$ with $d=22$.

Finally, some trees have two equal branches, such as those of degrees $126$ and $189$ with $d=32$. In these one considers the coefficient of $y^{-1}$ in the expansion of $f^{1/2}$ at $y=\infty$. It is a rational function of $x$ with poles at the two branches. The shape of a pole vertex determines the leading coefficients of this function at the two poles up to a few roots of unity, and the relations between them contradict the equations at the first split.

Since all trees in Table~\ref{rows} are excluded, Theorem~\ref{total} follows.

\end{document}